\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt,
            headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor,fancyhdr,microtype,booktabs}
\definecolor{navy}{HTML}{173349}
\definecolor{teal}{HTML}{006960}
\definecolor{slate}{HTML}{536B7E}
\usepackage[unicode,colorlinks=true,linkcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Positive unimodal self-similar profiles for the supercritical gKdV equation},
  pdfsubject={Existence for every real exponent greater than four}}
\fancypagestyle{opening}{\fancyhf{}
  \fancyfoot[C]{\small\color{slate}\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}
  {-2.7ex plus -.4ex minus -.2ex}{1.3ex plus .2ex}
  {\normalfont\Large\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}
  {-2.1ex plus -.3ex minus -.2ex}{1ex plus .2ex}
  {\normalfont\large\bfseries\color{navy}}}
\makeatother
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}%
  {\color{navy}\bfseries}{.}{.55em}{}
\theoremstyle{result}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\step}[1]{\par\smallskip\noindent{\bfseries\color{teal}#1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\Nset}{\mathcal N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\SSS}{\mathcal S}
\newcommand{\EE}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{20.74}{25}\selectfont\bfseries\color{navy}
Positive unimodal self-similar profiles\\[3pt]
for the supercritical gKdV equation\par}
\end{center}

	\begin{center}
		\Large Xining Wei, Zunming Yang, and Maolin Zhou
	\end{center}
	 \begin{center}
	 	Chern Institute of Mathematics and LPMC, Nankai University, Tianjin 300071, China.
	 \end{center}
	
\medskip
\noindent\textbf{Abstract.}
We construct a positive, strictly unimodal self-similar solution of
the focusing generalized Korteweg--de Vries equation with flux
$|u|^pu$ for every real $p>4$. Each time slice has one nondegenerate
maximum. The two terms of the Hamiltonian are separately finite and
cancel, while the mass is infinite. The proof uses a single shooting
argument for the whole range of exponents. To exclude stationary inflections in
the limiting profile, we compare slopes at equal heights. Near the peak
this gives $\max(pv'/v)>(64/3)^{1/3}$, while a stationary inflection
would bound the same maximum by $11/4$.

\section{Main theorem and proof strategy}\label{sec:main}
We consider the focusing generalized Korteweg--de Vries equation
\begin{equation}\label{pde}
 u_t+u_{xxx}+\partial_x(|u|^p u)=0,\qquad x\in\R .
\end{equation}
For a smooth function $f$ we use the Hamiltonian
\begin{equation}\label{ham}
 \HH(f)=\frac12\int_\R |f'(x)|^2\dd x
       -\frac1{p+2}\int_\R |f(x)|^{p+2}\dd x .
\end{equation}
Finite energy means that both integrals in \eqref{ham} are finite.

\begin{theorem}\label{thm}
For every real $p>4$, set $r=2/p$. There exist
$v\in C^\infty(\R)$, $Y\in\R$ and $a_-,a_+>0$ with the following
properties.

\smallskip\noindent
\textup{(i)} The profile is positive everywhere, solves
\begin{equation}\label{ode}
 v'''+\big((p+1)|v|^p-y\big)v'=rv\qquad (y\in\R),
\end{equation}
and has precisely one critical point. More explicitly,
\[
 v'>0\ \text{on }(-\infty,Y),\qquad v'(Y)=0,\quad v''(Y)<0,\qquad
 v'<0\ \text{on }(Y,\infty).
\]
At the two ends,
\begin{equation}\label{tails}
 v(y)=a_\pm |y|^{-r}\big(1+O(|y|^{-3})\big)
       \qquad (y\to\pm\infty).
\end{equation}

\smallskip\noindent
\textup{(ii)} For $\sigma\in\{-1,1\}$ and $\sigma t>0$ let
$\ell(t)=(3\sigma t)^{1/3}$. The function
\begin{equation}\label{wave}
 u_\sigma(t,x)=\ell(t)^{-r}v\big(\sigma x/\ell(t)\big)
\end{equation}
is a positive $C^\infty$ solution of \eqref{pde} on this open
time half-line. At every such $t$, set $c_\sigma(t)=\sigma\ell(t)Y$.
Then $\partial_x u_\sigma(t,x)>0$ for $x<c_\sigma(t)$ and
$\partial_x u_\sigma(t,x)<0$ for $x>c_\sigma(t)$. At $c_\sigma(t)$
the first spatial derivative vanishes and the second is negative.

\smallskip\noindent
\textup{(iii)} For $f=v$ and for every time slice
$f=u_\sigma(t,\cdot)$ in \textup{(ii)},
\begin{equation}\label{energy}
 f'\in L^2(\R),\qquad f\in L^{p+2}(\R),\qquad
 \HH(f)=0,\qquad \int_{\R}|f|^2\dd x=\infty .
\end{equation}
For $t<0$ the maximum satisfies
\[
 \max_{x\in\R}u_{-1}(t,x)
 =u_{-1}\big(t,-(-3t)^{1/3}Y\big)=(-3t)^{-2/(3p)}v(Y)
 \longrightarrow\infty\qquad(t\uparrow0).
\]
\end{theorem}

Theorem~\ref{thm} gives a finite-energy blow-up solution on $t<0$.
Its data at each $t_0<0$ lie outside $H^1(\R)$ because their mass
is infinite. The theorem makes no assertion of uniqueness or
stability of the profile. The two time half-lines are treated
separately, with no continuation across $t=0$.

\subsection{Scaling and reduction to the profile}
For $p>0$ and $\lambda>0$, the rescaling $u_\lambda(t,x)=\lambda^{2/p}
u(\lambda^3t,\lambda x)$ multiplies all three terms by
$\lambda^{3+2/p}$. For a square-integrable time slice, the change
of variable $z=\lambda x$ gives
\[
 \int_\R |u_\lambda(t,x)|^2\dd x
 =\lambda^{4/p-1}\int_\R |u(\lambda^3t,z)|^2\dd z .
\]
Thus $p=4$ is the mass-critical exponent and $p>4$ is the
mass-supercritical range. For positive solutions, writing the flux
as $u^m$ gives the equivalent convention $m=p+1>5$.

Fix $p>4$ and write
\[
 \mu=\frac1p,\qquad r=2\mu,\qquad \gamma=1-r,\qquad \rho=1-2r .
\]
In particular $rp=2$, $0<\mu<1/4$ and $0<\rho<1$.
We first show that the conclusions for $v$ imply those for $u_\sigma$.
Fix $\sigma$ and abbreviate $\ell=\ell(t)$ and $y=\sigma x/\ell$.
Since $\ell^3=3\sigma t$, we have $\ell'=\sigma\ell^{-2}$. Hence $y_t=-\sigma y\ell^{-3}$
and $y_x=\sigma/\ell$. The chain rule gives
\[
 \begin{aligned}
 (u_\sigma)_t&=-\sigma\ell^{-r-3}(rv+yv'),&
 (u_\sigma)_{xxx}&=\sigma\ell^{-r-3}v''',\\
 \partial_x(|u_\sigma|^pu_\sigma)
 &=\sigma\ell^{-r(p+1)-1}(p+1)|v|^p v'.
 \end{aligned}
\]
Since $r(p+1)+1=r+3$, the left side of \eqref{pde} is the
residual in \eqref{ode} times $\sigma\ell^{-r-3}$. Smoothness in
both variables follows from $\ell>0$ and smoothness of the profile.

For the shape at fixed $t$, observe that
\[
 (u_\sigma)_x=\sigma\ell^{-r-1}v'(y),\qquad
 (u_\sigma)_{xx}=\ell^{-r-2}v''(y),\qquad
 y-Y=\sigma(x-c_\sigma(t))/\ell .
\]
When $\sigma=-1$, points to the left of the peak correspond to
$y>Y$, where $v'<0$. The factor $\sigma$ makes $(u_\sigma)_x$
positive there. The other signs follow from the same formulas,
and the maximum is $\ell^{-r}v(Y)$ for either sign.

Finally, changing variables from $x$ to $y$ gives
\[
 \begin{aligned}
 \int_\R |(u_\sigma)_x|^2\dd x
   &=\ell^{-2r-1}\int_\R |v'|^2\dd y,\\
 \int_\R |u_\sigma|^{p+2}\dd x
   &=\ell^{1-r(p+2)}\int_\R v^{p+2}\dd y,\\
 \int_\R |u_\sigma|^2\dd x
   &=\ell^{1-2r}\int_\R v^2\dd y .
 \end{aligned}
\]
The first two factors agree since $rp=2$. The last equality
holds for nonnegative integrals, including the value $+\infty$.
Thus the profile assertions suffice for the entire theorem.

\subsection{The shooting argument}
We prescribe $a_-=(A/(p+1))^{1/p}$ and construct a continuous
family $v_A$ in Section~\ref{sec:left}. Let $\Nset$ consist of
the parameters for which $v_A$ rises to a nondegenerate maximum
and then falls to a simple first zero, with strict derivative
signs on both arcs. Section~\ref{sec:rise} derives the identities
used in the shooting argument. Section~\ref{sec:cross} proves
that $\Nset$ is open and contains all sufficiently small positive
parameters.

The difficulty is to retain strict signs in a limit. On a
nondecreasing positive arc any interior zero $s$ of $v'$ satisfies
$v''(s)=0$ and $v'''(s)=rv(s)>0$. Such a point is compatible with
monotonicity. To exclude it, suppose the peak occurs at $Y$ and
the descending arc reaches $h=v(Y)e^{-4/p}$. Let $a<Y$ satisfy
$v(a)=h$ and put $w=pv'/v$. Section~\ref{sec:strict} proves
\[
 v'>0\ \text{on }[a,Y),\qquad
 \left(\max_{[a,Y]}w\right)^3>\frac{64}{3}.
\]
A stationary inflection would therefore have to lie at $s<a$.
We show that it would force $w<11/4$ throughout $[s,Y]$.
The contradiction follows from $(11/4)^3<64/3$.

In Section~\ref{sec:limit} the same lower bound first controls
the crossing parameters and then prevents the peak from escaping
to infinity. We select the trajectory at $A_*=\sup\Nset$ without
assuming that $\Nset$ is connected. Section~\ref{sec:right} proves
the right asymptotic formula and the energy identity.

\section{Construction at the left end}\label{sec:left}
For $A=k^2\ge0$ we first construct a normalized solution $U_A$.
The parameter value $A=0$ will give uniform initial estimates for
small positive $A$. For $A>0$ set
\begin{equation}\label{scale}
 b_A=\left(\frac{A}{p+1}\right)^\mu,\qquad v_A=b_A U_A .
\end{equation}

\subsection{Finite initial data}
Consider the system
\begin{equation}\label{flow}
 k'=0,\qquad U'=d,\qquad
 d'=G+yU-\frac{k^2}{p+1}|U|^pU,\qquad G'=-\gamma U.
\end{equation}
Differentiating the equation for $d'$ gives
$U'''+(A|U|^p-y)U'=rU$. Indeed,
$(|U|^pU)'=(p+1)|U|^p U'$ even at a zero, where the derivative
of $s\mapsto |s|^ps$ is zero. Since $(p+1)b_A^p=A$, multiplication
by $b_A$ gives \eqref{ode} for $v_A$.
The vector field is $C^1$ even at $U=0$. For finite data, local
existence and uniqueness follow from the Picard--Lindel\"of theorem.
To obtain a global solution, set
\[
 H=1+k^2+U^2+d^2+G^2+
       \frac{k^2}{(p+1)(p/2+1)}(U^2)^{p/2+1}.
\]
The derivative of the last term cancels the nonlinear term in $2dd'$.
Consequently
\[
 H'=2Ud+2dG+2yUd-2\gamma GU,\qquad
 |H'|\le (M+3)H\quad (|y|\le M)
\]
by $2|ab|\le a^2+b^2$. Integrating the bound on $(\log H)'$ yields
$H(y)\le H(y_0)e^{(M+3)|y-y_0|}$ on the interval of existence
in $[-M,M]$. At any finite endpoint the state and its derivative
are therefore bounded. The state has a limit there and the local
theorem extends it past the endpoint. This proves global existence.
For initial states in a compact set the same estimate puts all
trajectories in a common ball on $[-M,M]$. A Lipschitz constant $L_0$
for the vector field on this ball bounds the distance at $y$ by
$e^{L_0|y-y_0|}$ times their initial difference, by Gr\"onwall's
inequality. This also gives continuous dependence of $U''$ by
\eqref{flow}.

\subsection{Rescaled errors}
Put $\tau=-y>0$ and use a dot for differentiation in $\tau$. Define
\[
 (X_0,X_1,X_2)=\tau^r(U,U',U'')(-\tau).
\]
Where $X_0>0$, the equation and $rp=2$ give
\begin{equation}\label{X}
 \dot X_0=\frac r\tau X_0-X_1,\qquad
 \dot X_1=\frac r\tau X_1-X_2,\qquad
 \dot X_2=\frac r\tau X_2-rX_0+(\tau+A\tau^{-2}X_0^p)X_1 .
\end{equation}
We seek a trajectory with $X_0\to1$. To determine the first
correction, substitute
$U(-\tau)=\tau^{-r}(1-D\tau^{-3})$. Then
the two parts of the normalized equation at $-\tau$ are
\[
 \begin{aligned}
 \tau U'-rU&=-3D\tau^{-r-3},\\
 U'''+AU^p U'&=\big(r(r+1)(r+2)+rA\big)\tau^{-r-3}
                       +O(\tau^{-r-6}).
 \end{aligned}
\]
Here $U'=r\tau^{-r-1}-(r+3)D\tau^{-r-4}$ and
$U^p=\tau^{-2}(1+O(\tau^{-3}))$. To cancel the indicated order, set
\[
 D=\frac r3\big((r+1)(r+2)+A\big),\qquad J_0=3D(4+2r),
\]
and define
\begin{equation}\label{err}
 \begin{aligned}
 \alpha&=\tau^3(X_0-1)+D,\\
 \beta&=\tau^4X_1-r\tau^3 X_0+3D,\\
 \chi&=\tau^4X_2-r(r+1)\tau^2X_0+J_0/\tau .
 \end{aligned}
\end{equation}
Here $J_0$ cancels the forcing term proportional to $\tau^{-1}$ in the equation
for $\dot\beta$ below. Inverting gives
\begin{equation}\label{invert}
 \begin{aligned}
 X_0&=1+\tau^{-3}(\alpha-D),&
 X_1&=rX_0/\tau+\tau^{-4}(\beta-3D),\\
 X_2&=r(r+1)X_0/\tau^2+\tau^{-4}(\chi-J_0/\tau).
 \end{aligned}
\end{equation}
In particular $\dot X_0=-(\beta-3D)/\tau^4$.
Write $L_A(x)=r(r+1)(r+2)x+rAx^{p+1}$, so $L_A(1)=3D$.
We claim that
\begin{equation}\label{errorsys}
 \dot\alpha=\frac{3\alpha-\beta}{\tau},\qquad
 \dot\beta=\frac{4+2r}{\tau}\beta-\chi,\qquad
 \dot\chi=\frac{4+r}{\tau}\chi+\tau\beta+\frac{\mathcal R}{\tau^2},
\end{equation}
where
\begin{equation}\label{res}
 \mathcal R=\big(r(r+1)+AX_0^p\big)(\beta-3D)
 -(5+r)J_0+\tau^3\big(L_A(X_0)-L_A(1)\big).
\end{equation}
Indeed, differentiating $\alpha$ gives
$3(\alpha-D)/\tau-(\beta-3D)/\tau$.
For $\beta$, the product rule gives
\[
 \dot\beta=(4+2r)\tau^3X_1-\tau^4 X_2-r(3+r)\tau^2X_0
 =\frac{(4+2r)(\beta-3D)+J_0}{\tau}-\chi .
\]
For $\chi$ the same rule first gives
\[
 \dot\chi=(4+r)\tau^3 X_2-r\tau^4X_0+
 (\tau^5+A\tau^2X_0^p)X_1
 -2r(r+1)\tau X_0-r(r+1)\tau^2\dot X_0-J_0/\tau^2 .
\]
Here $\tau^5X_1-r\tau^4X_0=\tau(\beta-3D)$. Substitution of
\eqref{invert} in the remaining terms gives $(4+r)\chi/\tau$,
$\tau L_A(X_0)$ and the first two terms of \eqref{res} divided by
$\tau^2$. This proves \eqref{errorsys}.

\subsection{A uniform limit of finite initial data}
Fix a compact interval $0\le k\le K_0$. Define
$E=\alpha^2+\tau\beta^2+\chi^2$. On $E\le1$, $\tau\ge L$,
we can choose $L\ge1$ so large that $1/2\le X_0\le2$ and $X_1>0$,
by \eqref{invert}. The functions $x^p$ and $L_A(x)$ and their first
derivatives are uniformly bounded on $[1/2,2]$ for these parameters.
In \eqref{res} we have $\tau^3|X_0-1|\le1+D$. For two states with
the same $k$, write $\Delta$ for the difference. The factor $\tau^3$
in \eqref{res} causes no loss. For a constant $C$ independent of
$k$ and $\tau$, the mean value theorem gives
\[
 \begin{aligned}
 \tau^3|L_A(X_0)-L_A(1)|&\le C(1+D),\\
 \tau^3|\Delta L_A(X_0)|&\le C\tau^3|\Delta X_0|=C|\Delta\alpha|,\\
 |\Delta (X_0^p(\beta-3D))|
    &\le 2^p|\Delta\beta|+C(1+3D)\tau^{-3}|\Delta\alpha|.
 \end{aligned}
\]
For the last line, take the difference of the factors one at
a time and use $|\beta|\le1$.
As $A,D,J_0$ are bounded, increasing $L$ now gives
\begin{equation}\label{lip}
 |\mathcal R|\le\tau,\qquad
 |\Delta\mathcal R|\le\tau\big(|\Delta\alpha|+|\Delta\beta|\big).
\end{equation}

Multiplying the three equations in \eqref{errorsys} by
$2\tau\alpha,2\tau^2\beta,2\tau\chi$, respectively, cancels the
mixed terms in $\beta\chi$. Including the derivative of the weight
$\tau$ gives
\begin{align}
 \tau\dot E
 &=6\alpha^2-2\alpha\beta+(9+4r)\tau\beta^2
     +(8+2r)\chi^2+2\chi\mathcal R/\tau \notag\\
 &\ge4E+\chi^2-(\mathcal R/\tau)^2 .\label{errbd}
\end{align}
The inequality uses $2|\alpha\beta|\le\alpha^2+\beta^2$ and
$2|\chi\mathcal R/\tau|\le\chi^2+(\mathcal R/\tau)^2$.

\step{A bound independent of the initial point}
For $T\ge L$ prescribe $\alpha=\beta=\chi=0$ at $T$.
Equations \eqref{invert} and \eqref{flow} determine finite data at
$y=-T$, including $G=U''-yU+A|U|^pU/(p+1)$.
Solve \eqref{flow} and follow the errors from $T$ down to $L$.
If $E$ first reached $1$ at $\tau_0$, then $E<1$ immediately to
its right, so $\dot E(\tau_0)\le0$. But \eqref{lip} and
\eqref{errbd} give $\tau_0\dot E(\tau_0)\ge3$. This proves $E\le1$
on $[L,T]$.

\step{Comparison of two initial points}
Take two such solutions with the same $k$ and endpoints
$S\ge T\ge L$. On the common interval $[L,T]$ write
$E_\Delta=(\Delta\alpha)^2+\tau(\Delta\beta)^2+(\Delta\chi)^2$.
The difference system has exactly the form \eqref{errorsys} with
$\Delta\mathcal R$ in place of $\mathcal R$. Hence
\[
 \tau\dot E_\Delta\ge4E_\Delta-
 (|\Delta\alpha|+|\Delta\beta|)^2\ge2E_\Delta .
\]
Here $(|\Delta\alpha|+|\Delta\beta|)^2\le
2((\Delta\alpha)^2+(\Delta\beta)^2)\le2E_\Delta$ since $\tau\ge1$.
Thus $(E_\Delta/\tau)'=(\tau\dot E_\Delta-E_\Delta)/\tau^2\ge0$.
At $T$ one triple is zero and the other has energy at most one.
It follows that
\begin{equation}\label{cauchy}
 E_\Delta(L)\le (L/T)E_\Delta(T)\le L/T .
\end{equation}
\step{Passage to the limit}
By \eqref{cauchy} the Euclidean distance between the triples at
$L$ is at most $\sqrt{L/T}$, independently of $k$.
They therefore converge uniformly on $[0,K_0]$. For each fixed
$T$ the initial data at $-T$ vary continuously with $k$.
The continuous dependence proved above transfers this property
to the triple at $L$. The uniform limit is consequently continuous
in $k$, including at $k=0$.

Use \eqref{invert} to recover the data at $-L$ from the limiting
triple, and solve \eqref{flow} with these data. On each compact
$y$-interval the Gr\"onwall bound, applied from $-L$, gives
convergence of $U,d,G$ to this solution. Equation \eqref{flow}
then gives convergence of $U''$ as well. For each fixed $\tau\ge L$
we can take $T\to\infty$ with $T\ge\tau$ in the estimate $E(\tau)\le1$.
This proves the same estimate for the limiting solution.
Increasing $L$ or $K_0$ gives the same limit on the overlap,
since the initial data at $-T$ in \eqref{err} are unchanged.

By \eqref{invert}, as $\tau\to\infty$ we have uniformly on
compact parameter intervals
\begin{equation}\label{left}
 X_0=1+O(\tau^{-3}),\qquad
 \tau X_1=rX_0+O(\tau^{-3}),\qquad
 \tau^2 X_2=r(r+1)X_0+O(\tau^{-2}).
\end{equation}
In particular $U_A,U_A'>0$ far to the left. By \eqref{scale},
$v_A$ has the left asymptotic in \eqref{tails} with $a_-=b_A$.
The map $A\mapsto U_A$ is continuous in $C^2$ on every compact
spatial interval, including at $A=0$, since $k=\sqrt A$ is continuous.

\section{Identities on the increasing side}\label{sec:rise}
Fix $A>0$ and write $v=v_A$. The estimates on the
increasing side below allow $v'=0$, as required for the limit.
Where $v>0$,
equation \eqref{ode} has a smooth vector field, so repeated
differentiation gives $v\in C^\infty$ there. Define
\begin{equation}\label{FI}
 F=v''+v^{p+1}-yv,\qquad
 I=\frac{(v')^2}{2}-vv''+\frac{y v^2}{2}-\frac{p+1}{p+2}v^{p+2}.
\end{equation}
Differentiating gives $F'=v'''+((p+1)v^p-y)v'-v$ and
$I'=-v(v'''+((p+1)v^p-y)v')+v^2/2$. Hence
\begin{equation}\label{FIp}
 F'=-\gamma v,\qquad I'=\frac{\rho}{2}v^2,\qquad
 (v')^2=\left(y-\frac{2}{p+2}v^p\right)v^2+2vF+2I .
\end{equation}
Indeed, in $2vF+2I$ the terms in $vv''$ cancel and the
coefficient of $v^{p+2}$ is $2-2(p+1)/(p+2)=2/(p+2)$.

The logarithmic slope is well defined even at a zero of $v'$. Put
\begin{equation}\label{defs}
 V=(p+1)v^p,\quad q=V-y,\quad
 w=\frac{v'}{\mu v},\quad z=w',\quad \kappa=z+\mu w^2 .
\end{equation}
Then $v''=\mu v\kappa$ and $v'''=\mu v(z'+3\mu wz+\mu^2w^3)$.
Dividing \eqref{ode} by $\mu v$ yields
\begin{equation}\label{wode}
 V'=Vw,\qquad w'=z,\qquad z'=2-qw-3\mu wz-\mu^2w^3 .
\end{equation}

\subsection{A monotone quantity for the logarithmic slope}
Assume $v>0$ and $v'\ge0$ on $(-\infty,d]$. We want to bound
$w'=z$ from below. The auxiliary function $W$ below measures the
distance from the proposed lower bound. The role of $\SSS$ is to
detect the first possible zero of $W$. Set
\[
 k_0=(1+\mu)(1+2\mu),\qquad
 W=vv''-(v')^2+\frac p{p+2}v^{p+2},\qquad
 \SSS=2WW''-(W')^2+qW^2.
\]
Since $vv''-(v')^2=\mu v^2z$ and $k_0=(p+1)(p+2)/p^2$, we have
\begin{equation}\label{W}
 W=\mu v^2(z+V/k_0),\qquad
 W'=rv^2-Fv',\qquad W''=(1+r)vv'-Fv'' .
\end{equation}
Indeed, $W'=vv'''-v'v''+pv^{p+1}v'$, and
$-qv+pv^{p+1}=yv-v^{p+1}$. The formula for $W''$ follows from
$2r+\gamma=1+r$. Differentiating it and using $qv-F=pv^{p+1}-v''$
gives
\[
 \begin{aligned}
 W'''+qW'
 &=(1+r)(v')^2+2vv''-F(v'''+qv')+rqv^2\\
 &=(1+r)(v')^2+(2-r)vv''+2v^{p+2}\\
 &=(2-r)W+3(v')^2+\frac6{p+2}v^{p+2}.
 \end{aligned}
\]
In $\SSS'$ the terms in $W'W''$ cancel. Thus
\begin{equation}\label{S}
 \SSS'=2W(W'''+qW')+(Vw-1)W^2
 =(3-2r+Vw)W^2+6W(v')^2+\frac{12}{p+2}Wv^{p+2}.
\end{equation}

At $y=-\tau$, equations \eqref{left} and \eqref{defs} give
\[
 V=A\tau^{-2}(1+O(\tau^{-3})),\quad
 w=2/\tau+O(\tau^{-4}),\quad
 \kappa=\frac{r(r+1)}{\mu\tau^2}+O(\tau^{-4}),\quad
 z=2/\tau^2+O(\tau^{-4}).
\]
For the last expansion, note that $z=\kappa-\mu w^2$ and
$r(r+1)/\mu-4\mu=2$. In particular $W>0$ near $-\infty$.
Since $F=O(\tau^{1-r})$,
\eqref{W} gives $W=O(\tau^{-2r-2})$, $W'=O(\tau^{-2r})$ and
$W''=O(\tau^{-2r-1})$. As $q=O(\tau)$, each term in $\SSS$
tends to zero. If $W$ had a first zero, \eqref{S} would make
$\SSS$ strictly increasing from zero up to that point. There
$\SSS=-(W')^2\le0$, a contradiction. We have proved
\begin{equation}\label{K}
 W>0,\quad \SSS>0,\quad z>-V/k_0,\qquad
 K:=w^2+2V/k_0,\quad K'=2w(z+V/k_0)\ge0 .
\end{equation}

\subsection{Position and curvature estimates}
Define
\[
 J=\kappa+\frac V{1+\mu},\qquad B=J-2y,\qquad
 \theta_0=1-\frac{1}{2(1+\mu)}=\frac{1+2\mu}{2(1+\mu)}.
\]
By \eqref{K}, $J>\mu w^2+V(1/(1+\mu)-1/k_0)>0$.
Using \eqref{wode} gives
\[
 J'=2-(V-y)w-\mu wz-\mu^2w^3+\frac{Vw}{1+\mu}
    =2+yw-\mu wJ.
\]
Subtracting $2$ and adding $wB/2$ gives
$B'+wB/2=(1/2-\mu)wJ$. Since $(\sqrt V)'=w\sqrt V/2$,
we obtain $(\sqrt V B)'=(1/2-\mu)\sqrt V\,wJ\ge0$.
As $\tau\to\infty$, $B(-\tau)=2\tau+O(\tau^{-2})$ and
$\sqrt{V(-\tau)}\sim\sqrt A/\tau$. Consequently
\begin{equation}\label{position}
 \sqrt V B\ge2\sqrt A,\qquad B>0,\qquad
 q>\theta_0 V-\kappa/2 .
\end{equation}
Here the last inequality is $V-y>V-J/2$.

One further identity will give information at a stationary point.
Let
\begin{equation}\label{curv}
 \EE=(v'')^2+q(v')^2-2rvv',\qquad
 \frac{\EE}{\mu^2v^2}=\kappa^2+qw^2-4w .
\end{equation}
The second formula uses \eqref{defs} and $2r/\mu=4$.
Differentiating the first yields
\begin{equation}\label{curvp}
 \EE'=2v''(v'''+qv'-rv)+(q'-2r)(v')^2
      =(Vw-1-4\mu)(v')^2 .
\end{equation}
At $-\infty$, $\EE\to0$ by \eqref{left}, since
$q(v')^2$ and $vv'$ are $O(\tau^{-2r-1})$ and $(v'')^2$ is
$O(\tau^{-2r-4})$. Also $Vw\to0$ and $v'>0$ there.
Thus $\EE'<0$ and $\EE<0$ sufficiently far to the left.

\begin{lemma}\label{start}
If $v>0$ and $v'\ge0$ on $(-\infty,s]$ and $v'(s)=v''(s)=0$, then
\[
 V(s)>\tfrac32(1+2\mu),\qquad q(s)>1+2\mu .
\]
\end{lemma}
\begin{proof}
Since $\EE(s)=0$ and $\EE<0$ near $-\infty$, some earlier point
has $\EE'>0$. There $Vw>1+4\mu$ by \eqref{curvp}.
By $w(s)=0$ and \eqref{K}, $w^2\le 2(V(s)-V)/k_0$ at this point.
It follows that
\[
 (1+4\mu)^2<V^2w^2\le\frac{2V^2(V(s)-V)}{k_0}
 \le\frac{8V(s)^3}{27k_0},
\]
since $\lambda^2(1-\lambda)$ has maximum $4/27$ at $\lambda=2/3$
on $[0,1]$. We used $\lambda=V/V(s)\in[0,1]$ since $V'=Vw\ge0$.
Consequently $V(s)^3>27k_0(1+4\mu)^2/8>27(1+2\mu)^3/8$,
which proves the first bound.

At $s$ we have $w=z=\kappa=0$, so $q(s)>\theta_0 V(s)$ by
\eqref{position}. Also $W=\mu v^2 V/k_0$, $W'=rv^2$ and $W''=0$
there. Inserting these values in $\SSS(s)>0$ gives
\[
 0<\frac{\SSS(s)}{v(s)^4}
    =\frac{\mu^2}{k_0^2}q(s)V(s)^2-r^2 ,
 \qquad q(s)V(s)^2>4k_0^2.
\]
Multiplying by $q(s)^2/V(s)^2>\theta_0^2$ and using
$2\theta_0 k_0=(1+2\mu)^2$ gives
$q(s)^3>4\theta_0^2 k_0^2=(1+2\mu)^4>(1+2\mu)^3$.
\end{proof}

\section{Crossing trajectories}\label{sec:cross}
We say that $A>0$ belongs to $\Nset$ if there are $Y<\zeta$ such that
\begin{equation}\label{cross}
 \begin{gathered}
 v_A>0\ \text{on }(-\infty,\zeta),\qquad v_A(\zeta)=0,\\
 v_A'>0\ \text{on }(-\infty,Y),\qquad v_A'(Y)=0,\qquad v_A''(Y)<0,
 \qquad v_A'<0\ \text{on }(Y,\zeta].
 \end{gathered}
\end{equation}
This is an open condition. Indeed, choose $c<Y<d<\zeta<t$ with
$v''<0$ on $[c,d]$, $v'<0$ on $[d,t]$, $v(d)>0$ and $v(t)<0$.
Such a choice follows from $v''(Y)<0$ and $v'(\zeta)<0$.
These inequalities and $v,v'>0$ on $(-\infty,c]$ persist under
small changes of $A$ by compact convergence and the uniform left
estimates \eqref{left}. The derivative then has a unique zero in
$(c,d)$ by strict concavity. Positivity on $[c,d]$ follows from
positivity at the two ends, and strict decrease on $[d,t]$ gives
a simple zero. This proves openness.

\begin{proposition}\label{small}
For some $A_0>0$ we have $(0,A_0)\subset\Nset$.
\end{proposition}
\begin{proof}
We first keep $v$ small up to a fixed large point $T$. Beyond
$T$, growth forces $v^p$ to catch up with $3y/2$. At that height
the solution bends down so strongly that it returns to the same
height within one unit of $y$. A positive lower bound on $I$ at
the return will carry the solution through zero.

All choices below are made for a fixed $p>4$. They need not be
uniform as $p\downarrow4$.

\step{Control up to a fixed large point}
Choose a fixed $y_0<0$ with $U_A,U_A'>0$ on $(-\infty,y_0]$
for $0\le A\le1$. As $A\downarrow0$, $v(y_0)\to0$ and
\[
 \frac{v'(y_0)}{v(y_0)}\longrightarrow\frac{U_0'(y_0)}{U_0(y_0)}>0,
 \qquad
 \frac{v''(y_0)}{v(y_0)}\longrightarrow\frac{U_0''(y_0)}{U_0(y_0)}.
\]
At $y_0$ the two ratios
\[
 \frac{F}{v}=\frac{v''}{v}+v^p-y_0,\qquad
 \frac{I}{v^2}=\frac12\left(\frac{v'}v\right)^2-\frac{v''}v
     +\frac{y_0}{2}-\frac{p+1}{p+2}v^p
\]
are therefore bounded. First choose $c>0$ with
$2c<U_0'(y_0)/U_0(y_0)$, then take $M\ge\max\{1,1/c\}$ sufficiently
large. For every small enough $A>0$ we have
\[
 v'(y_0)\ge2cv(y_0),\qquad |F(y_0)|\le Mv(y_0),\qquad
 |I(y_0)|\le Mv(y_0)^2 .
\]
Set $\delta=\min\{1,(pc)^2\}$. Choose $b$ so large that
\[
 b\ge\max\{10^4,4M+10\},\qquad
 \rho^2 b\ge10^8,\qquad \rho b\ge4(M+1).
\]
These choices are possible because $\rho>0$. Fix
$T=b+M+bM+400$. Only now do we decrease the allowed upper bound
for $A$, using $V(y_0)\to0$ to ensure
\begin{equation}\label{tiny}
 V(y_0)<\delta\exp\big(-p(T+4M)(T-y_0)\big).
\end{equation}

Consider the interval from $y_0$ to $T$ up to the first possible
occurrence of $v'=0$ or $V=\delta$. On this interval, including
a possible first contact, $v>0$ and $v'\ge0$. By \eqref{K},
\[
 w(y)^2\ge w(y_0)^2+\frac2{k_0}\big(V(y_0)-V(y)\big)
 \ge (2pc)^2-2\delta\ge(pc)^2 .
\]
As $w\ge0$, this gives $v'\ge cv$.
Consequently $Mv\pm F$ and $Mv^2\pm I$ are nondecreasing, since
their derivatives are bounded below by $(Mc-\gamma)v$ and
$(2Mc-\rho/2)v^2$, respectively. Hence $|F|\le Mv$, $|I|\le Mv^2$,
and \eqref{FIp} gives $(v')^2\le(y+4M)v^2$.
Hence $w\le p\sqrt{T+4M}\le p(T+4M)$. Integrating $(\log V)'=w$
and using \eqref{tiny} gives
\[
 V(y)\le V(y_0)\exp\big(p(T+4M)(y-y_0)\big)<\delta .
\] The lower bound on $v'$ excludes the other
stopping condition. All estimates therefore hold through $T$.

\step{Improved bounds at \(T\)}
On $[b,T]$, $2v^p/(p+2)\le1$, so \eqref{FIp} gives
\[
 (y-1-4M)v^2\le(v')^2\le(y+4M)v^2,\qquad
 2v\le v'\le\sqrt{2y}\,v .
\]
In particular $3200v'\le\rho yv$ since $2\cdot3200^2<10^8\le\rho^2y$.
It follows that
\[
 \begin{aligned}
 (v\pm F)'&\ge (2-\gamma)v\ge v(b),\\
 (v^2-I)'&\ge (4-\rho/2)v^2\ge v(b)^2,\\
 (yI-400v^2)'&=I+\tfrac\rho2 yv^2-800vv'\\
 &\ge(-M+\rho y/4)v^2\ge v(b)^2 .
 \end{aligned}
\]
At $b$ the initial values of $v\pm F$, $v^2-I$ and $yI-400v^2$
are bounded below by $(1-M)v(b)$, $(1-M)v(b)^2$ and
$-(bM+400)v(b)^2$, respectively.
Integration over the length $T-b=M+bM+400$ proves that at $T$
\begin{equation}\label{launch}
 |F|\le v,\qquad 400v^2\le yI,\qquad I\le v^2.
\end{equation}

\step{Reaching the nonlinear regime}
At $T$ we have $v^p<3T/2$. Whenever $v^p\le3y/2$ and $y\ge T$,
\[
 y-\frac{2v^p}{p+2}\ge \left(1-\frac3{p+2}\right)y\ge\frac y2 .
\]
At $T$, \eqref{FIp} and \eqref{launch} give $(v')^2\ge(T/2-2)v^2$,
so $v'>v$ since $v'(T)>0$. Until $v^p=3y/2$ or $v'=v$ first
occurs, we have $(v+F)'=v'-\gamma v\ge0$ and $I'>0$,
whence $F\ge-v$ and $I>0$. It follows again that
$(v')^2\ge(y/2-2)v^2>v^2$, excluding a first equality $v'=v$.
Also $F\le v$ since $F$ decreases and $v$ increases, and
$I\le v^2$ since $(v^2-I)'>0$. Hence $(v')^2\le(y+4)v^2\le2yv^2$.
The estimate $3200v'\le\rho yv$ still holds, so
$(yI-400v^2)'\ge I+\rho yv^2/4>0$. This propagates \eqref{launch}.
Since $v(y)\ge v(T)e^{y-T}$ while these inequalities hold,
there is a finite first $a>T$ with $v(a)^p=3a/2$.

\step{Return to the same height}
Write $m=v(a)$. While $v\ge m$ in $[a,a+1]$, $F\le F(a)\le m$
and $v^p-y\ge a/2-1\ge1+a/4$. Therefore
\[
 v''=F-(v^p-y)v\le-am/4,\qquad
 v(a+h)\le m+v'(a)h-am h^2/8 .
\]
Since $0<v'(a)\le\sqrt{2a}\,m$, we have $v>m$ just to the
right of $a$. If there were no return before $a+1$, the quadratic
bound would hold up to $h=1$ and give
$v(a+1)\le m(1+\sqrt{2a}-a/8)<m$ because $a>128$.
Thus there is a first return $d\in(a,a+1)$ to $m$.
By Rolle's theorem $v'$ vanishes in $(a,d)$. Strict concavity on
$[a,d]$ makes this zero $Y$ unique, with $v''(Y)<0$ and $v'(d)<0$.
The maximum of the quadratic occurs at $h=4v'(a)/(am)$,
so $v\le m+2v'(a)^2/(am)\le5m$ on $[a,d]$. Integrating $F'=-\gamma v$ from $a$ to $d$
and using $I'>0$ gives
\[
 F(d)\ge-m-5m=-6m,\qquad I_d:=I(d)\ge400m^2/a .
\]

\step{A simple zero}
We claim that until the first zero after $d$,
\begin{equation}\label{fast}
 -v'>v+\tfrac12\sqrt{I_d}.
\end{equation}
At $d$, and on any ensuing interval where $v>0$ and $-v'\ge v$,
we have $v\le m$ and $F-v\ge-7m$. Indeed,
$(F-v)'=-\gamma v-v'\ge0$ on such an interval.
Since $v^p\le3a/2$ and $y\ge a$, \eqref{FIp} yields
\[
 (v')^2\ge \frac a2 v^2-14mv+2I_d
 \ge \frac a4 v^2+I_d
 >\big(v+\tfrac12\sqrt{I_d}\big)^2 .
\]
Indeed, $14mv\le av^2/4+196m^2/a$, and $196m^2/a<I_d$.
The last square is at most $2v^2+I_d/2$.
At $d$ the squared estimate uses only the endpoint values.
The sign $v'(d)<0$ therefore proves \eqref{fast} at $d$.
If equality first occurred later while $v>0$, then $-v'\ge v$
would hold up to that point, where the strict squared estimate
would still apply. This is impossible. Integrating \eqref{fast}
gives $v(y)\le m-(y-d)\sqrt{I_d}/2$ until the first zero.
It follows that a zero $\zeta\le d+2m/\sqrt{I_d}$ exists, and
$v'(\zeta)\le-\sqrt{I_d}/2$ by continuity.
Together with the strict signs already proved, this gives \eqref{cross}.
\end{proof}

\section{Strict increase before the peak}\label{sec:strict}
Suppose $v=v_A$ is positive and nondecreasing up to a point $Y$
with $v'(Y)=0$. Suppose also that $v$ remains positive and $v'<0$
on $(Y,d]$ for some $d>Y$ with $v(d)\le v(Y)e^{-4/p}$.
This last hypothesis holds before any finite first zero reached by
strict descent. It also holds for a positive trajectory decreasing
to zero at infinity.

\subsection{Comparison at equal heights}
A positive solution cannot be constant on a nontrivial interval,
since \eqref{ode} would give $rv=0$. Hence $v$ is strictly increasing
as a function on $(-\infty,Y]$, even though its derivative could
still vanish. Set $h=v(Y)e^{-4/p}$. Since $v(-\infty)=0$, there
are unique $a<Y<b\le d$ on the two arcs with $v(a)=v(b)=h$.
We want to measure the difference of the two squared slopes at a
common height $l$. In \eqref{FIp}, replacing every undifferentiated
$v$ outside $F$ and $I$ by $l$ makes the nonlinear term constant.
This suggests defining
\[
 H_l(y)=yl^2+2lF(y)+2I(y),\qquad T_l(y)=p\log(v(y)/l).
\]
Since $2\gamma=1+\rho$, \eqref{FIp} gives
\begin{equation}\label{height}
 \begin{aligned}
 H_l'&=l^2-2\gamma lv+\rho v^2=-(v-l)(l-\rho v),\qquad T_l'=w,\\
 H_l(y)&=v'(y)^2+\frac{2}{p+2}l^{p+2}
       \qquad\text{if }v(y)=l .
 \end{aligned}
\end{equation}
The height $h$ was chosen so that $p\log(v(Y)/h)=4$. The number
$4$ comes from $p(1-\rho)=4$, the identity that controls the sign
of $l-\rho v$ in \eqref{height}. For $u\ge l>0$ and
$t=p\log(u/l)\le4$, use
$1-l/u\le\log(u/l)\le u/l-1$. These inequalities follow by
applying $\log x\le x-1$ to $l/u$ and $u/l$, with strictness
for $u>l$. Thus
\[
 p(u-l)\ge lt,\qquad
 p(l-\rho u)=4u-p(u-l)\ge u(4-t)\ge l(4-t).
\]
In particular $l-\rho u>0$ when $u>l$, even at $t=4$, and
\begin{equation}\label{gap}
 p^2(u-l)(l-\rho u)\ge l^2t(4-t).
\end{equation}

Take $x\in[a,Y)$ and let $\xi\in(Y,b]$ satisfy
$v(x)=v(\xi)=l$. For $x<y<\xi$ we have $l<v(y)\le v(Y)$,
so $0<T_l(y)\le4$. Thus $H_l'<0$ there and \eqref{height} gives
$v'(x)^2>v'(\xi)^2$. Since the signs are known, we obtain
\begin{equation}\label{speeds}
 v'(x)>-v'(\xi)>0,\qquad w(x)>-w(\xi)>0 .
\end{equation}
This proves strict positivity of $v'$ on $[a,Y)$ without dividing
by the slope on either arc.

\begin{lemma}\label{cubic}
For $m=\max_{[a,Y]}w$ we have $m^3>64/3$.
\end{lemma}
\begin{proof}
Every $\xi\in(Y,b]$ has a matching $x\in[a,Y)$ by continuity
and strict increase of $v$ on $[a,Y]$. Equation \eqref{speeds}
gives $-w(\xi)<w(x)\le m$. Thus $m>0$ and $-w\le m$ on $[Y,b]$,
including $Y$ where $w=0$.
Put $T=T_h$ and $\Phi(t)=2t^2-t^3/3$. Then $0\le T\le4$ and
$\Phi'(T)=T(4-T)$. By \eqref{height} and \eqref{gap},
\[
 (mp^2H_h\pm h^2\Phi(T))'
 \le h^2 T(4-T)(-m\pm w).
\]
Use the plus sign on $[a,Y]$ and the minus sign on $[Y,b]$.
Both right sides are nonpositive. Since $T(a)=T(b)=0$ and $T(Y)=4$,
integration on the two intervals gives
\[
 \begin{aligned}
 h^2\Phi(4)&\le mp^2\big(H_h(a)-H_h(Y)\big),\\
 h^2\Phi(4)&\le mp^2\big(H_h(Y)-H_h(b)\big).
 \end{aligned}
\]
Adding, then using \eqref{height} at the two endpoints, gives
\[
 \begin{aligned}
 \tfrac{64}{3}h^2=2h^2\Phi(4)
 &\le mp^2\big(H_h(a)-H_h(b)\big)\\
 &=mp^2\big(v'(a)^2-v'(b)^2\big)
 <mp^2v'(a)^2=mh^2w(a)^2\le h^2m^3 .
 \end{aligned}
\]
The strict inequality uses $v'(b)<0$.
\end{proof}

\subsection{An upper bound from a stationary inflection}
Our aim is to prevent $w$ from reaching $11/4$ if it starts
at an interior point with $w=w'=0$. Since $w$ can first reach this
level only from below, we estimate $z_+^2=(\max\{z,0\})^2$ by a
polynomial $Q(w)$ with $Q(11/4)<0$. The other three polynomials
will give the bounds needed for the differential inequality.
For $t\in\R$ put
\begin{equation}\label{poly}
 \begin{aligned}
 P(t)&=1+\frac{3t^2}{10}+\frac{t^4}{100},&
 U(t)&=\frac35+\frac{t^2}{25},\\
 Q(t)&=\frac1{100}+\frac{401t}{100}-\frac{t^2}{10}-\frac{t^5}{15},&
 R(t)&=\frac{11t^4}{600}-\frac{t^3}{3}+\frac{4t^2}{5}+\frac{49}{30}.
 \end{aligned}
\end{equation}
With $z_+=\max\{z,0\}$, the exact signs in Appendix~\ref{sec:cert} give
\begin{equation}\label{constraints}
 0\le t\le11/4,\quad z_+^2\le Q(t)
 \quad\Longrightarrow\quad U(t)z<P(t),\qquad z<R(t).
\end{equation}
We also have $P'(t)=tU(t)$, $2P(t)-t^2=(t^2-10)^2/50$
and $Q(11/4)=-3131/15360<0$.

\begin{lemma}\label{upper}
Suppose $v>0$, $v'\ge0$ on $(-\infty,Y]$ and
$v'(s)=v''(s)=0$ at some $s<Y$. Then $w<11/4$ on $[s,Y]$.
\end{lemma}
\begin{proof}
At $s$, $w=z=0$, and Lemma~\ref{start} bounds $V(s)$ and $q(s)$
from below. Define
\[
 c_\mu=(\tfrac12-\mu)(\tfrac14-\mu),\qquad
 \eta=\tfrac{11}{12}+2\mu,\qquad
 X=\frac{V}{V(s)},\qquad
 C=q+\tfrac12z+(\mu^2-c_\mu)w^2 .
\]
Here $0<c_\mu\le1/8$ and $c_\mu+\mu=1/8+\mu/4+\mu^2\ge1/8$.
Using $q'=Vw-1$ in \eqref{wode} gives
\begin{equation}\label{Ceq}
 \begin{aligned}
 X'&=wX,\qquad
 C'=w\left(V-\tfrac12(C+c_\mu w^2)\right),\\
 z'&=2+(\tfrac12-3\mu)wz-w(C+c_\mu w^2).
 \end{aligned}
\end{equation}
Indeed, in $C'$ the constants $-1$ and $1$ cancel, the coefficient
of $wz$ is $-3\mu/2+2(\mu^2-c_\mu)=-1/4$, and the remaining
terms are $Vw-qw/2-\mu^2w^3/2$. The last equation follows by
substituting $q=C-z/2-(\mu^2-c_\mu)w^2$.

We shall bound $z_+^2$ by $Q(w)$. To do so we first impose the
weaker bounds in \eqref{constraints} and show that they persist.
Consider the inequalities
\begin{equation}\label{guards}
 w\le11/4,\qquad U(w)z\le P(w),\qquad z\le R(w).
\end{equation}
All three are strict at $s$. Work on any initial interval $[s,x]\subset[s,Y]$ where
\eqref{guards} holds. We prove estimates that make all three
inequalities strict at $x$.

\step{Growth of \(V\)}
The identity $P'(w)=wU(w)$ relates the second inequality in
\eqref{guards} to $X'=wX$. Since $w\ge0$, we have
\[
 \left(\frac{P(w)}{X}\right)'=\frac{w}{X}\big(U(w)z-P(w)\big)\le0.
\]
The ratio starts at one. Therefore
\begin{equation}\label{Xlow}
 P(w)\le X,\qquad w^2\le2P(w)\le2X .
\end{equation}

\step{A lower bound for the coefficient in \(z'\)}
Let $D_1=C-\eta X$. Then $D_1(s)=q(s)-\eta>0$, and
\[
 D_1'+\tfrac12wD_1
   =w\big((V(s)-\tfrac32\eta)X-\tfrac12 c_\mu w^2\big)\ge0.
\]
Indeed, $V(s)-3\eta/2>3(1+2\mu)/2-3\eta/2=1/8$ and
$c_\mu w^2/2\le X/8$. Multiplication by $\sqrt X$ gives
$(\sqrt X D_1)'\ge0$, so $C\ge\eta X$. Since
$2\mu X\ge\mu w^2$ and $c_\mu+\mu\ge1/8$, \eqref{Xlow} gives
\begin{equation}\label{Cbound}
 C+c_\mu w^2\ge\tfrac{11}{12}P(w)+2\mu X+c_\mu w^2
           \ge\tfrac{11}{12}P(w)+w^2/8 .
\end{equation}

\step{A scalar inequality for \(z_+^2\)}
The function $f=z_+^2-Q(w)$ is $C^1$ with
$f'=2z_+z'-Q'(w)z$, including at $z=0$.
For $z\ge0$, we have $(1-6\mu)wz\le wz\le wR(w)$.
Thus \eqref{Ceq} and \eqref{Cbound} give
\[
 \begin{aligned}
 2z'&\le 4+wR(w)-2w\big(\tfrac{11}{12}P(w)+w^2/8\big)\\
 &=4-w/5-w^4/3=Q'(w)-1/100 .
 \end{aligned}
\]
In this computation the coefficients of $w^3$ and $w^5$
are $4/5-11/20-1/4=0$ and $11/600-11/600=0$, respectively.
Thus $f'\le0$ when $z\ge0$. If $z<0$ and $f>0$, then $Q(w)<0$.
Since $Q(0)>0$ and $Q''(t)=-1/5-4t^3/3<0$ for $t\ge0$,
the mean value theorem gives $Q'(w)<0$. Hence $f'=-Q'(w)z<0$
in this case too. As $f(s)=-1/100$, the function cannot become
positive. Otherwise, on a component of $\{f>0\}$ it would be
nonincreasing from a left endpoint with value zero. This proves
\begin{equation}\label{phase}
 z_+^2\le Q(w).
\end{equation}

At $x$, \eqref{phase} excludes $w=11/4$ because $Q(11/4)<0$.
The other two inequalities in \eqref{guards} are strict by
\eqref{constraints}. Thus a first equality in \eqref{guards}
is impossible, which proves the lemma.
\end{proof}

\begin{proposition}\label{strict}
Under the hypotheses at the start of Section~\ref{sec:strict},
$v'(y)>0$ for every $y<Y$.
\end{proposition}
\begin{proof}
If $v'(s)=0$ for some $s<Y$, then $v'$ has a local minimum at
$s$, so $v''(s)=0$. By \eqref{speeds}, $s<a$.
Lemma~\ref{upper} would give $m<11/4$ on the whole comparison
interval $[a,Y]$. This contradicts Lemma~\ref{cubic} because
$(11/4)^3=1331/64<64/3$.
\end{proof}

\section{The limiting trajectory}\label{sec:limit}
We need to prevent two possible losses of compactness. Crossing
parameters must stay bounded, and the maximum must remain at a
finite point in the limit. The same local estimate addresses both. Once $V$ is large,
small values of $w$ and $z$ prevent $w$ from reaching the lower
bound of Lemma~\ref{cubic}. In the proof below the term $3w^2-4w$
is chosen so that its derivative cancels $2z(2-3w)$ when $z\ge0$.

\subsection{A local estimate at large \texorpdfstring{$V$}{V}}
\begin{lemma}\label{local}
Suppose $v>0$, $v'\ge0$ and $B\ge0$ on $[a,d]$, and
\[
 V(a)\ge9,\qquad w(a)\le1,\qquad z(a)\le1.
\]
Then $w<2$ and $z<2$ throughout $[a,d]$.
\end{lemma}
\begin{proof}
We have $V\ge9$ by $V'=Vw\ge0$. Up to a possible first point where
$w=2$ or $z=2$, consider
\[
 \Theta=z_+^2+3w^2-4w,\qquad \Theta(a)\le1 .
\]
When $z\ge0$ we have $0\le w,z\le2$ and
$y\le(z+\mu w^2+V)/2$ by $B\ge0$. Hence
\[
 q+3\mu z+\mu^2w^2
 \ge V/2-z/2-\mu(1/2-\mu)w^2
 \ge9/2-1-1/4>3 ,
\]
where $\mu(1/2-\mu)\le1/16$. Equation \eqref{wode} gives
$z'\le2-3w$ and therefore
$\Theta'=2zz'+(6w-4)z\le0$.
If $z<0$ and $\Theta>1$, then $3w^2-4w>1$ and $w\ge0$ imply
$6w-4>0$. Thus $\Theta'=(6w-4)z<0$.
Consequently $\Theta$ is nonincreasing on each interval where
$\Theta>1$. Since $\Theta(a)\le1$, continuity rules out every such
interval, and $\Theta\le1$ up to the possible first contact.
At $w=2$ one would have $\Theta\ge4$, and at $z=2$ one would have
$\Theta\ge4-4/3$ by completing the square in $3w^2-4w$.
Both alternatives are impossible.
\end{proof}

\begin{proposition}\label{bounded}
Every $A\in\Nset$ satisfies $A<96^2$.
\end{proposition}
\begin{proof}
Let $Y$ be the maximum in \eqref{cross}. On the part of
$(-\infty,Y]$ where $y\le-27$ and $V\le9$, we have
$q\ge27+V\ge4V$. While $\EE<0$, \eqref{curv} implies
\[
 w>0,\qquad qw<4,\qquad
 \kappa^2<4w-qw^2\le 4/q .
\]
Indeed, $w=0$ would give $\EE\ge0$, and
$4w-qw^2=4/q-q(w-2/q)^2$. Hence $w<1$, $z\le\kappa<1$
and $Vw<1$. By \eqref{curvp}, $\EE'\le0$. Since $V$ is nondecreasing,
the region in question is an interval extending to $-\infty$.
Thus $\EE$ stays negative, since it is initially negative and
nonincreasing up to any proposed first zero.

If $V$ reached $9$ at a point $d\le\min\{Y,-27\}$, we would have
$w<1$ up to $d$, and $w(d),z(d)<1$. By \eqref{position} and
Lemma~\ref{local} we would have $w<2$ from $d$ to $Y$.
This contradicts Lemma~\ref{cubic}, which applies because a crossing
trajectory descends to zero. Thus $V<9$ for $y\le\min\{Y,-27\}$.
In particular $Y>-27$, since otherwise the estimate $w(Y)>0$
would contradict $v'(Y)=0$. At $-27$ we now have
\[
 0<B=\kappa+V/(1+\mu)+54<1+9+54=64 .
\]
By \eqref{position}, $2\sqrt A\le\sqrt V B<3\cdot64$, as claimed.
\end{proof}

\subsection{Two restrictions inherited from crossing trajectories}
By Proposition~\ref{small}, Proposition~\ref{bounded} and openness,
\[
 0<A_*:=\sup\Nset\le96^2,\qquad A_*\notin\Nset .
\]
Indeed, if $A_*\in\Nset$, openness would put a larger parameter
in $\Nset$, contradicting the definition of its supremum. For each
$n\ge1$, take $A_n\in\Nset$ with $A_*-1/n<A_n<A_*$ and set
$v_n=v_{A_n}$, $v=v_{A_*}$. We have $v_n\to v$ in $C^2$ on
compact intervals. Suppose $v>0$ on $(-\infty,d]$.
All $\sqrt{A_n}$ lie in $[0,96]$. Hence \eqref{left} supplies a
single $L>|d|$ with $v_n(-\tau)\ge b_{A_n}\tau^{-r}/2>0$
for $\tau\ge L$. On $[-L,d]$ let $\delta_d=\min v>0$.
Compact convergence gives $v_n\ge\delta_d/2$ there for large $n$.
Combining the two intervals shows that $d$ precedes the first
zero of $v_n$. Also $V_n,w_n,z_n$ converge to
$V,w,z$ at each fixed point where $v>0$, since $z=v''/(\mu v)-\mu w^2$.

Consequently, for $a<d$ with $v>0$ on $(-\infty,d]$, neither
of the following configurations can occur.
\begin{align}
 &v'(a)<0,\qquad v'(d)>0, \label{turn}\\
 &V(a)>9,\quad w(a)<1,\quad z(a)<1,\quad
 V(d)>e^4V(a),\quad v'(d)>0 .\label{pair}
\end{align}
Each involves only strict inequalities at two fixed points and
would persist for large $n$. Since $v_n>0$
through $d$, the inequality $v_n'(d)>0$ puts $d$ before the peak
$Y_n$. Then $v_n'(a)>0$, excluding \eqref{turn}.

Under \eqref{pair}, Lemma~\ref{local} and \eqref{position} give
$w_n<2$ on $[a,Y_n]$. At the left comparison point $l_n$ of
Section~\ref{sec:strict}, $v_n(l_n)=e^{-4/p}v_n(Y_n)$, so
$V_n(l_n)=e^{-4}V_n(Y_n)\ge e^{-4}V_n(d)>V_n(a)$.
Hence $l_n>a$ and $w_n<2$ on $[l_n,Y_n]$, contrary to
Lemma~\ref{cubic}.

\subsection{Existence of a finite peak}
First, no eventually positive solution of \eqref{ode} can converge
to a finite number $m>0$ at $+\infty$. Indeed, with
$c=(1-r/2)m$ we have $\gamma m<c<m$, so
$(F+cy)'=c-\gamma v\to c-\gamma m>0$. Thus $F+cy\to+\infty$ and
\[
 v''=(F+cy)+y(v-c)-v^{p+1}\longrightarrow+\infty .
\]
Eventually $v''\ge1$, which after two integrations contradicts
convergence to $m$.

\step{Ruling out an everywhere nondecreasing limit}
Suppose $v'\ge0$ on $\R$. Then $v$ is positive by its left tail,
and the preceding argument implies $v\to\infty$ and $V\to\infty$.
There are arbitrarily large $y$ with $w(y)<1$. Otherwise
$v'\ge v/p$ eventually, so $v$ grows at least exponentially and
$v^p\ge y+1$ for large $y$. Since $F$ decreases,
$v''=F-(v^p-y)v\le F(0)-v\le-1$ eventually, contradicting $v'\ge0$.

Choose $b$ such that $V>9$ on $[b,\infty)$, and choose $c>b+1$
with $w(c)<1$. There is a point $a\in[b,c]$ with $w(a)<1$ and
$z(a)<1$. Otherwise $w'=z\ge1$ wherever $w<1$ on $[b,c]$.
If $w$ attained $1$ there, integrating from its last such point
to $c$ would give $w(c)>1$. If it never attained $1$, then $w<1$
throughout $[b,c]$ and $w(c)\ge w(b)+c-b>1$. Both are impossible.
Now take $b_1>a$ with $V(b_1)>e^4V(a)$ and $c_1>b_1$ with
$v(c_1)>v(b_1)$. The mean value theorem gives $d\in(b_1,c_1)$
with $v'(d)>0$. Since $V(d)\ge V(b_1)$, this is precisely
\eqref{pair}. Hence $v'$ is negative somewhere.

\step{The first change of sign}
Define $Y=\inf\{y:v'(y)<0\}$. The set is nonempty and bounded below
by the left estimates. We have $v'\ge0$ to the left of $Y$,
$v(Y)>0$, and $v'(Y)=0$ by continuity and the definition of the
infimum. Negative slopes occur arbitrarily close to $Y$ on its
right. If $v''(Y)>0$, then $v'>0$ immediately to its right.
If $v''(Y)=0$, then $v'''(Y)=rv(Y)>0$ by \eqref{ode}.
Taylor's formula would give
$v'(Y+h)=rv(Y)h^2/2+o(h^2)>0$ for small $h>0$.
Thus $v''(Y)<0$.

\subsection{Strict descent and positivity}
As long as $v$ stays positive after $Y$, its derivative is
nonpositive by \eqref{turn}, since it is negative just to the right
of $Y$. At any subsequent point with $v'=0$ in this positive
interval, $v'$ would have a local maximum. Then $v''=0$ and
$v'''=rv>0$, contradicting the second derivative test for $v'$.
This proves strict descent.

Suppose that $v$ has a finite first zero $\zeta>Y$.
Then $v'(\zeta)\le0$. If $v'(\zeta)=0$, then
\[
 v''(\zeta)=\lim_{h\downarrow0}\frac{v'(\zeta)-v'(\zeta-h)}{h}\ge0
\]
by strict descent. The values of $F$ and $W$ at $\zeta$ are given
by their continuous extensions from the left.
Consequently $F(\zeta)=v''(\zeta)\ge0$, and $F\ge0$ on $[Y,\zeta]$
by \eqref{FIp}, using continuity at $\zeta$.
But then \eqref{W} gives $W'=rv^2-Fv'>0$ on $(Y,\zeta)$,
whereas $W(Y)>0$ by \eqref{K} and $W(\zeta)=0$. Thus
$v'(\zeta)<0$. Since the descent reaches $v(Y)e^{-4/p}$ before
$\zeta$, Proposition~\ref{strict} yields $v'>0$ on $(-\infty,Y)$.
All of \eqref{cross} now holds for $A_*$, contradicting
$A_*\notin\Nset$.

We conclude that $v>0$ on $\R$ and $v'<0$ on $(Y,\infty)$.
The limit at $+\infty$ exists by monotonicity and must be zero by
the positive-limit exclusion above. Hence the comparison height
is again reached and Proposition~\ref{strict} gives $v'>0$
everywhere to the left of $Y$. Positivity allows repeated
differentiation of \eqref{ode} on the whole line. This proves the
smoothness and critical point assertions of Theorem~\ref{thm}.

\section{Right asymptotics and energy}\label{sec:right}
It remains to prove that the coefficient at $+\infty$ is positive,
to control the relative error, and to compute the energy. We have
$v(y)\downarrow0$ as $y\to+\infty$, so $V(y)\to0$. Set
\[
 \LL f=-f''+(y-V)f,\qquad g=-v',\qquad e=v'' .
\]
Equation \eqref{ode} gives $\LL g=rv$. Its derivative is
$\LL g'+(1-V')g=-rg$. Since $g'=-e$, the two equations are
\begin{equation}\label{Lin}
 \LL g=rv,\qquad \LL e=(1+r-V')g .
\end{equation}

\begin{lemma}\label{comparison}
Suppose $f$ is $C^2$ and nonnegative on a right half-line,
$\liminf_{y\to\infty}f(y)=0$, and $\LL f\le M y^{-\beta}$
there for some $M>0$ and $\beta\ge0$. Then
$f(y)=O(y^{-\beta-1})$.
\end{lemma}
\begin{proof}
For $h(y)=y^{-\beta-1}$ we have
\[
 \LL h=y^{-\beta}\left(1-\frac Vy-
                \frac{(\beta+1)(\beta+2)}{y^3}\right).
\]
Choose $b>0$ so large that $y-V>0$ and
$\LL h\ge y^{-\beta}/2$ on $[b,\infty)$.
Take $C\ge2M$ with $Ch(b)\ge f(b)$. For every $\eps>0$
there are arbitrarily large $d>b$ with $f(d)<\eps$.
The function $f-Ch-\eps$ is nonpositive at both ends of $[b,d]$
and its image under $\LL$ is nonpositive there. A positive
interior maximum would have nonpositive second derivative and
strictly positive image under $\LL$, a contradiction. For each
fixed $y\ge b$ choose such a $d>y$, then let $\eps\downarrow0$.
This gives $f(y)\le Ch(y)$.
\end{proof}

\subsection{Eventual convexity and the sign of \texorpdfstring{$F$}{F}}
Since $g>0$ on $(Y,\infty)$ and $\int_b^\infty g\dd y=v(b)$
for $b>Y$, we have $\liminf g=0$. The first equation of
\eqref{Lin} and Lemma~\ref{comparison} with $\beta=0$ give
$g=O(y^{-1})$. Hence $V'=-(p+1)pv^{p-1}g\to0$.
The right side of the second equation is positive and $O(y^{-1})$.

There are arbitrarily large points where $e\ge0$.
Otherwise $g'=-e>0$ eventually, inconsistent with $g>0$ and
$g\to0$. Choose one such point $b$ so far out that $y-V>0$
and $\LL e>0$ for $y\ge b$. Between $b$ and any later point
where $e\ge0$, a negative minimum would give $\LL e<0$.
Thus $e\ge0$ throughout $[b,\infty)$. Moreover
$\int_b^\infty e\dd y=g(b)$, so $\liminf e=0$. Applying
Lemma~\ref{comparison} with $\beta=1$ gives $e=O(y^{-2})$.

It follows that $W=ve-g^2+pv^{p+2}/(p+2)\to0$.
If $F\ge0$ everywhere after $Y$, then $W'=rv^2+Fg>0$ there,
contradicting $W(Y)>0$. As $F'=-\gamma v<0$, we have $F<0$
for all sufficiently large $y$.

\subsection{The leading coefficient and the error}
For $y>0$ define $Z=-y^{-\gamma}F$ and $D_2=e+v^{p+1}$.
Since $F=D_2-yv$ and $\gamma+r=1$,
\begin{equation}\label{Z}
 y^rv=Z+y^{-\gamma}D_2,\qquad
 Z'=\gamma y^{-\gamma-1}(F+yv)=\gamma y^{-\gamma-1}D_2 .
\end{equation}
Eventually $Z>0$ and $0\le D_2\le1$. Thus $Z$ increases and
$Z'\le\gamma y^{-\gamma-1}$, whose integral on a right half-line
is finite. We obtain a finite limit $a_+>0$ and, by \eqref{Z},
$y^rv\to a_+$.

Now $v=O(y^{-r})$. Apply Lemma~\ref{comparison} to the two
equations in \eqref{Lin}, first with $\beta=r$ and then with
$\beta=r+1$. The nonnegativity and lower limit conditions were
proved above, and $1+r-V'$ is bounded. This gives
\begin{equation}\label{derright}
 g=O(y^{-r-1}),\qquad e=O(y^{-r-2}).
\end{equation}
Since $r(p+1)=r+2$, we have $D_2=O(y^{-r-2})$.
In \eqref{Z} this gives $Z'=O(y^{-4})$ and
$y^{-\gamma}D_2=O(y^{-3})$. Integrating from $y$ to infinity yields
$a_+-Z(y)=O(y^{-3})$, so $y^rv=a_++O(y^{-3})$.
Together with \eqref{left} and \eqref{scale}, this proves
\eqref{tails} with $a_-=b_{A_*}>0$.

\subsection{Separate integrability and the energy identity}
The tail estimates \eqref{left} and \eqref{derright} give
$v'=O(|y|^{-r-1})$ and $v''=O(|y|^{-r-2})$ at both ends.
Together with \eqref{tails} and $rp=2$, they yield
\[
 |v'|^2=O(|y|^{-2r-2}),\qquad
 v^{p+2}=O(|y|^{-r(p+2)})=O(|y|^{-2r-2}).
\]
Since $2r+2>1$ and $v$ is smooth on compact intervals, the two
integrals defining $\HH(v)$ are finite separately.
On the other hand, $a_+>0$ implies $v(y)\ge a_+y^{-r}/2$
for $y$ large enough. For such $b$ and $L>b$,
\[
 \int_b^L v(y)^2\dd y
 \ \ge\ \frac{a_+^2}{4}\frac{L^{1-2r}-b^{1-2r}}{1-2r}
 \ \longrightarrow\ \infty ,
\]
since $1-2r=1-4/p>0$. In particular the mass integral plays
no role in the cancellation of the two finite energy terms below.

Set $D_2=v''+v^{p+1}$ on the whole line. By \eqref{ode},
$D_2'=yv'+rv$. Define
\[
 \mathcal P=\frac{D_2^2}{2}
 -y\left(\frac{(v')^2}{2}+\frac{v^{p+2}}{p+2}\right)-rvv'.
\]
Differentiation gives
\[
 \begin{aligned}
 \mathcal P'
 &=D_2(yv'+rv)-\frac{(v')^2}{2}-\frac{v^{p+2}}{p+2}
   -yv'D_2-r(v')^2-rvv''\\
 &=-\left(\tfrac12+r\right)(v')^2+
             \left(r-\tfrac1{p+2}\right)v^{p+2}\\
 &=-(1+2r)\left(\frac{(v')^2}{2}-\frac{v^{p+2}}{p+2}\right),
 \end{aligned}
\]
where $r(p+2)=2+2r$. At both ends $D_2=O(|y|^{-r-2})$ and
the remaining terms of $\mathcal P$ are $O(|y|^{-2r-1})$.
Thus $\mathcal P(\pm\infty)=0$. For every $L>0$,
\[
 (1+2r)\!\int_{-L}^{L}\left(\frac{(v')^2}{2}
          -\frac{v^{p+2}}{p+2}\right)\dd y
 =\mathcal P(-L)-\mathcal P(L).
\]
The two terms on the left have absolutely convergent integrals.
Letting $L\to\infty$ gives $(1+2r)\HH(v)=0$. As $r>0$, this yields
\[
 \frac12\int_\R |v'|^2\dd y
 =\frac1{p+2}\int_\R v^{p+2}\dd y<\infty .
\]
This proves \eqref{energy} for the profile. The scaling formulas of
Section~\ref{sec:main} now give \eqref{energy} for both
solutions in \eqref{wave}, completing the proof of
Theorem~\ref{thm}.\hfill$\square$

\section*{Formal verification}
\phantomsection
\addcontentsline{toc}{section}{Formal verification}
The Lean declaration \texttt{GKdV.supercritical\_gkdv} gives
Theorem~\ref{thm} in Lean 4.19.0 with Mathlib v4.19.0.
Its only inputs are a real $p$ and a proof of $4<p$. The proof constructs
the profile, then derives the two time-dependent solutions from
that same profile. It includes joint smoothness away from $t=0$,
the spatial derivative signs, nondegeneracy, both integrability
statements, zero energy and infinite mass.
The declarations \texttt{GKdV.main} and
\texttt{GKdV.shooting\_theorem} isolate the profile and the
selection at $\sup\Nset$. The four columns in Appendix~\ref{sec:cert} are checked
as \texttt{GKdV.Poly.appendix1} through \texttt{appendix4}.

\clearpage
\appendix
\section{Polynomial sign checks}\label{sec:cert}
For the polynomials in \eqref{poly}, put
$G_1=P^2-U^2Q$, $G_2=R^2-Q$ and $G_3=R$. We verify
\begin{equation}\label{signs}
 G_1(t)>0,\qquad G_2(t)>0,\qquad G_3(t)>0
 \qquad(0\le t\le11/4).
\end{equation}
It then follows from $z_+^2\le Q(t)$ that
\[
 (U(t)z_+)^2\le U(t)^2 Q(t)<P(t)^2,\qquad
 z_+^2\le Q(t)<R(t)^2 .
\]
Since $U,P,R$ are positive and $z\le z_+$, these are exactly the
bounds needed for \eqref{constraints}.

For clarity, the following calculation uses only integer
coefficients. For $G$ of degree $n$ and $a<b/d$ with $d>0$ set
\[
 \mathcal T(G;a,b,d)(x)=(1+dx)^n
                       G\!\left(\frac{a+bx}{1+dx}\right).
\]
For $x\ge0$ the argument ranges from $a$ to $b/d$ with the
right endpoint attained in the limit. If the constant and leading
coefficients of $\mathcal T$ are positive and the intermediate
coefficients are nonnegative, $G>0$ on the closed interval.
Indeed the leading coefficient is $d^nG(b/d)$.

The four columns below give the coefficients of $x^j$ in
\[
 \begin{aligned}
 C_1&=750000\,\mathcal T(G_1;0,1,1),&
 C_2&=750000\,\mathcal T(G_1;1,11,4),\\
 C_3&=360000\,\mathcal T(G_2;0,11,4),&
 C_4&=600\,\mathcal T(G_3;0,11,4).
 \end{aligned}
\]
To reproduce each column, write the indicated multiple of $G$
as $\sum_{i=0}^n g_i t^i$. Its transformed coefficient of $x^j$
is obtained by expanding
$\sum_i g_i(a+bx)^i(1+dx)^{n-i}$, giving
\[
 \sum_{i=0}^n g_i
 \sum_{k=\max(0,j-n+i)}^{\min(i,j)}
 \binom{i}{k}\binom{n-i}{j-k}a^{i-k}b^kd^{\,j-k}.
\]
For example $600R(t)=980+480t^2-200t^3+11t^4$, so
\[
 C_4=980(1+4x)^4+480(11x)^2(1+4x)^2
       -200(11x)^3(1+4x)+11(11x)^4 .
\]
\begin{center}
\small
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$j$ & $C_1$ & $C_2$ & $C_3$ & $C_4$\\
\midrule
0 & 747300   & 103331        & 956800      & 980\\
1 & 5643000  & 2975340       & 14738000    & 15680\\
2 & 18717840 & 75707976      & 102210400   & 152160\\
3 & 35649720 & 1520461320    & 408500800   & 449320\\
4 & 42757968 & 19153665426   & 3195730360  & 276411\\
5 & 33331428 & 149537161620  & 12358560960 & \\
6 & 16855452 & 734478267936  & 7227790720  & \\
7 & 5387508  & 2230524162120 & 4916246640  & \\
8 & 1036347  & 3858693005211 & 81212256921 & \\
9 & 103331   & 2932748516380 &             & \\
\bottomrule
\end{tabular}
\end{center}
The first two columns give the sign of $G_1$ on $[0,1]$ and
$[1,11/4]$. The last two give the signs of $G_2$ and $G_3$
on the entire interval. This proves \eqref{signs}.

\end{document}